\documentclass[11pt]{article}
\usepackage{libertine}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage[colorlinks=false]{hyperref}
\usepackage{microtype}
\hypersetup{pdftitle={Chromatic numbers of zero-divisor graphs of 2 x 2 matrices over principal ideal rings},
  pdfauthor={Responsible person: Yufeng Liu}}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}

\newcommand{\Z}{\mathbb{Z}}

\title{Chromatic numbers of zero-divisor graphs of\\ $2\times2$ matrices over principal ideal rings}
\author{Responsible person: Yufeng Liu\\Hokkaido University\\ORCID 0009-0006-8032-7848\\{\small(Primarily AI-generated text; no human author claimed)}}
\date{1 January 2027}

\begin{document}
\maketitle

\begin{abstract}
Let $R\cong R_1\times\dots\times R_r$ be a finite commutative principal ideal ring, where $R_i$ is a chain ring with residue field of order $q_i$ and nilpotency index $t_i$. We determine the chromatic number of the zero-divisor graph of the matrix ring $M_2(R)$: it is $\prod_i\mu_i-1+\sum_{t_i\ \mathrm{odd}}\sigma(q_i+1)$, where $\mu_i$ is $q_i^{2t_i}$ or $q_i^{2t_i-1}$ according as $t_i$ is even or odd, and $\sigma(n)$ is the least $k$ with $\binom{k}{\lfloor k/2\rfloor}\ge n$. The clique number is $\prod_i\mu_i-1+2\,\#\{i:t_i\ \mathrm{odd}\}$. Hence the graph is weakly perfect if and only if every $t_i$ is even. The results are formally verified in Lean~4.
\end{abstract}

\section{Introduction}
For a ring $A$ let $\Gamma(A)$ be the graph whose vertices are the nonzero zero divisors of $A$, two distinct vertices $x,y$ being adjacent if $xy=0$ or $yx=0$. Let $\chi$ and $\omega$ be its chromatic and clique numbers; the graph is \emph{weakly perfect} if $\chi=\omega$. Beck~\cite{beck} conjectured that zero-divisor graphs of commutative rings have this property, which is not true in general; for noncommutative rings see Akbari and Mohammadian~\cite{am}. For an integer $n\ge1$ let $\sigma(n)$ be the least $k$ with $\binom{k}{\lfloor k/2\rfloor}\ge n$.

A \emph{chain ring} is a finite commutative local principal ideal ring; we write $(\pi)$ for its maximal ideal, $\mathbb F_q$ for the residue field and $t$ for the nilpotency index of $\pi$. Every finite commutative principal ideal ring is a product $R\cong R_1\times\dots\times R_r$ of chain rings, with parameters $q_i,t_i$. Put $\mu_i=q_i^{2t_i}$ if $t_i$ is even and $\mu_i=q_i^{2t_i-1}$ if $t_i$ is odd.

\begin{theorem}\label{main}
For every finite commutative principal ideal ring $R$,
\[\chi(\Gamma(M_2(R)))=\prod_{i=1}^r\mu_i-1+\sum_{t_i\ \mathrm{odd}}\sigma(q_i+1),\qquad\omega(\Gamma(M_2(R)))=\prod_{i=1}^r\mu_i-1+2\,\#\{i:t_i\ \mathrm{odd}\}.\]
In particular $\Gamma(M_2(R))$ is weakly perfect if and only if every $t_i$ is even.
\end{theorem}

The last statement follows as $q+1\ge3$ gives $\sigma(q+1)\ge3$.

\begin{corollary}\label{zm}
Let $m\ge2$ and let $s$ be the product of the primes dividing $m$ to an odd power. Then $\chi(\Gamma(M_2(\Z/m\Z)))=m^2/s-1+\sum_{p\mid s}\sigma(p+1)$.
\end{corollary}

For example, $\chi=34$ and $\omega=33$ for $m=8$, and $\chi=9$, $\omega=7$ for $\mathbb F_2\times\mathbb F_2$. The clique numbers are a special case of~\cite{pir}; the new content is the chromatic number. For $M_2(\mathbb F_q)$ zero-divisor graphs were studied by Ashrafi and Tadayyonfar~\cite{at}; we have not had access to the full text of that paper and make no claim of novelty for the case of a single field, which is included because the proof covers it.

\section{Levels}
Fix a chain ring $R$. A nonzero $x\in M_2(R)$ has \emph{level} $v$ if $x\in M_2(\pi^vR)\setminus M_2(\pi^{v+1}R)$. We colour the vertices of a level $v$ with $2v<t$ as follows. Put $m=t-2v\ge1$. A vector in $R^2$ is \emph{unimodular} if one of its entries is a unit, and $P_m$ denotes the set of points of the projective line over $R/(\pi^m)$, that is, of lines spanned by unimodular vectors modulo $\pi^m$; $|P_m|=q^m+q^{m-1}$. For $w=(w_1,w_2)^{\mathsf T}$ let $w^\perp=(-w_2,w_1)$.

\begin{lemma}\label{rank}
Let $x,y$ have level $v$ and $xy=0$. Then there are unimodular $a,w,b,w'$ with $x\equiv\pi^vaw^\perp$ and $y\equiv\pi^vb\,w'^\perp$ modulo $\pi^{t-v}$, and $b$, $w$ span the same line modulo $\pi^m$.
\end{lemma}
\begin{proof}
Write $x=\pi^vx_1$ and $y=\pi^vy_1$, where $x_1,y_1$ have a unit entry. From $xy=0$ we get $x_1y_1\equiv0\pmod{\pi^m}$. A column $c$ of $y_1$ containing a unit is unimodular, and $x_1c\equiv0$. Any row $r$ with $rc\equiv0$ is a multiple of $c^\perp$ modulo $\pi^m$, so $x_1\equiv ac^\perp$, and $a$ is unimodular because $x_1$ has a unit entry. Applying the same argument to a unimodular row of $x_1$ shows that $y_1\equiv b\,w'^\perp$ with $b,w'$ unimodular. As $c$ is a column of $y_1$ with a unit entry, $b$ and $c$ span the same line. Take $w=c$.
\end{proof}

The lines of $a$ and of $w$ in $P_m$, the \emph{head} $h(x)$ and the \emph{tail} $\tau(x)$, depend only on $x$: if $x\equiv\pi^vaw^\perp\equiv\pi^va'w'^\perp\pmod{\pi^{t-v}}$ then $aw^\perp\equiv a'w'^\perp\pmod{\pi^m}$. By Lemma~\ref{rank}, if two vertices of level $v$ satisfy $xy=0$, then both have a head and a tail and $h(y)=\tau(x)$.

\paragraph{The colours of level $v$.}
Vertices of level $v$ without head and tail have no neighbour of the same level and may get any colour of the level. Let $x$ be a vertex with $h(x)=\tau(x)=p$. If $u$ is a fixed generator of $p$, then $x\equiv c\,\pi^vuu^\perp\pmod{\pi^{t-v}}$ with $c$ a unit, and $\pi^vc$ modulo $\pi^{t-v}$ depends on $c$ modulo $\pi^m$ only. Hence there are at most $(q^m-q^{m-1})q^{4v}$ such $x$ for each $p$. We give them distinct colours from a set of that size, the same set for all $p$. Vertices with $h(x)\ne\tau(x)$ use a second set of $k_v$ colours, where $k_v$ is the least $k$ with $\binom{k}{\lfloor k/2\rfloor}\ge|P_m|$: choose distinct $\lfloor k_v/2\rfloor$-subsets $S_p$, $p\in P_m$, and colour $x$ by an element of $S_{\tau(x)}\setminus S_{h(x)}$.

This is proper. Let $x\ne y$ have level $v$ and, say, $xy=0$, so $h(y)=\tau(x)$. If both are of the first kind, then $h(x)=\tau(x)=h(y)=\tau(y)$, and their colours differ by choice. If both are of the second kind, the colour of $x$ lies in $S_{\tau(x)}=S_{h(y)}$ and that of $y$ does not. Vertices of different kinds use different sets.

Thus the vertices of level $v$ can be properly coloured with $N_v=(q^m-q^{m-1})q^{4v}+k_v$ colours, where $k_v=\sigma(|P_m|)\le|P_m|$ and $m=t-2v$.

\section{Colouring one chain ring}
\begin{proposition}\label{col}
Let $R$ be a chain ring, $\mu$ as above, and $k=0$ if $t$ is even, $k=\sigma(q+1)$ if $t$ is odd. There are disjoint sets of colours $K$ and $S$ with $|K|=\mu$ and $|S|=k$, and a colouring of all of $M_2(R)$ by $K\cup S$ such that distinct $x,y$ with $xy=0$ or $yx=0$ receive different colours, and $x^2\ne0$ whenever the colour of $x$ lies in $S$.
\end{proposition}

\subsection{Even nilpotency index}
Let $t=2s$. We colour \emph{all} of $M_2(R)$ with $q^{4s}$ colours so that distinct $x,y$ with $xy=0$ or $yx=0$ receive different colours. The colour set is $B=M_2(\pi^sR)$, which has $q^{4s}$ elements, and every $x\in B$ gets the colour $x$. Let $G=\{\pi^sg:g\in\mathrm{GL}_2(R)\}\subseteq B$. Then $|G|=|\mathrm{GL}_2(\mathbb F_q)|\,q^{4(s-1)}$. If $x\notin B$ and $y=\pi^sg\in G$, then $xy\ne0$ and $yx\ne0$, because $g$ is invertible and $\pi^sx\ne0$. So it suffices to colour the graph on $M_2(R)\setminus B$ properly with colours from $G$. The elements outside $B$ have level $v<s$. We give different levels disjoint sets of $N_v$ colours, so only the edges inside one level matter, and these are handled in Section~2.

It remains to check that $N=\sum_{v=0}^{s-1}N_v\le|G|$, where $m=2(s-v)$. Let $s=1$, so $N=q^2-q+k_0$. If $q=2$, then $|P_2|=6=\binom42$, so $k_0\le4$ and $N\le6=|G|$. If $q\ge3$, then $N\le2q^2\le(q^2-1)(q^2-q)=|G|$. Let $s\ge2$. Reversing the order of summation in the second part,
\[N\le\sum_{v=0}^{s-1}q^{2v}\bigl((q-1)q^{2s-1}+(q+1)q\bigr)\le q^{2s}\sum_{v=0}^{s-1}q^{2v}\le\frac{q^{4s}}3,\]
since $q+1\le q^{2s-2}$ and $q^2-1\ge3$. On the other hand $|G|=(q^2-1)(q^2-q)q^{4s-4}\ge q^{4s}/3$. Hence $N\le|G|$.

Here $K=B$ has $q^{4s}=\mu$ elements and $S$ is empty.

\subsection{Odd nilpotency index}
Let $t=2s+1$ with $s\ge0$. An element of level $s$ can be written $x=\pi^sy$, and the reduction $\bar y\in M_2(\mathbb F_q)\setminus\{0\}$ of $y$ modulo $\pi$ depends only on $x$. Since $\pi^{2s}\ne0=\pi^{2s+1}$, two such elements satisfy $xx'=0$ if and only if $\bar y\bar y'=0$. Let $P=P_1$, and fix a spanning vector for each $p\in P$. The matrices of rank one in $M_2(\mathbb F_q)$ are the $\mu'ab^\perp$ with $a,b\in P$ and $\mu'\in\mathbb F_q^\times$, and $(ab^\perp)(cd^\perp)=0$ if and only if $c=b$. For $p\in P$ let $L_p$ be the set of $x$ of level $s$ with $\bar y$ a multiple of $pp^\perp$; then $|L_p|=(q-1)q^{4s}$.

Let $k=\sigma(q+1)$. We colour all of $M_2(R)$ using three disjoint sets of colours: $U'=M_2(\pi^{s+1}R)$, a set $M$ with $(q-1)q^{4s}$ elements, and a set $S$ with $k$ elements. The total is $q^{4s+1}+k$, and the colour of $0$ will be used only once.

\paragraph{Levels above $s$.} Every $x\in M_2(\pi^{s+1}R)$ gets the colour $x\in U'$.

\paragraph{Level $s$.} Write $x=\pi^sy$. If $\bar y$ is invertible (possible as a zero divisor only for $s\ge1$), then all neighbours of $x$ lie in $M_2(\pi^{s+1}R)$, and we give $x$ a colour of $S$. If $\bar y=\mu'pp^\perp$, that is $x\in L_p$, we give $x$ a colour of $M$ by a bijection $L_p\to M$ chosen below; two elements of $L_p$ and $L_{p'}$ with $p\ne p'$ are not adjacent. If $\bar y=\mu'ab^\perp$ with $a\ne b$, choose once and for all distinct $\lfloor k/2\rfloor$-subsets $T_p\subseteq S$, $p\in P$, and give $x$ a colour of $T_b\setminus T_a$. Two adjacent elements of this kind correspond to $(a,b)$ and $(b,d)$, say, and their colours lie in $T_b$ and outside $T_b$.

\paragraph{Levels below $s$.} For $s=0$ there is no level below $s$, so let $s\ge1$. Let $G_p$ be the set of $x=\pi^sy\in L_p$ with $\det y\in\pi R\setminus\pi^2R$ (for $s\ge1$ this does not depend on the choice of $y$), and let $H=\{\pi^{s+1}g:g\in\mathrm{GL}_2(R)\}\subseteq U'$.

\begin{lemma}\label{safe}
Let $s\ge1$, let $z$ have level $v<s$ and let $x\in H\cup\bigcup_pG_p$. Then $zx\ne0$ and $xz\ne0$.
\end{lemma}
\begin{proof}
Write $z=\pi^vw$ where $w$ has a unit entry. Let $x=\pi^sy\in G_p$ and $zx=0$. Then $wy\in M_2(\pi^{s+1-v}R)\subseteq M_2(\pi^2R)$, so $\det(y)\,w=(wy)\,\mathrm{adj}(y)\in M_2(\pi^2R)$. As $\det y$ is $\pi$ times a unit, $w\in M_2(\pi R)$, a contradiction. For $xz=0$ use $\mathrm{adj}(y)(yw)$. Let $x=\pi^{s+1}g\in H$ and $zx=0$. Then $wg\in M_2(\pi^{s-v}R)\subseteq M_2(\pi R)$, and $g$ is invertible, so again $w\in M_2(\pi R)$; similarly for $xz=0$.
\end{proof}

Here $|G_p|=(q-1)^2q^{4s-1}$: there are $q-1$ choices of $\mu'$ and $q^{4s}$ elements of $L_p$ over each, and $\det y$ modulo $\pi^2$ is an affine function with nonzero linear part of the next digit of $y$, so it avoids $0$ for the fraction $1-1/q$ of them. Also $|H|=|\mathrm{GL}_2(\mathbb F_q)|\,q^{4(s-1)}$. Fix $M_0\subseteq M$ with $|M_0|=|G_p|$ and choose the bijections $L_p\to M$ so that $G_p$ maps onto $M_0$ for every $p$. By Lemma~\ref{safe}, a colour in $M_0$ or in $H$ may be given to a vertex of level $v<s$: all vertices of level at least $s$ with that colour lie in $\bigcup_pG_p\cup H$. So it suffices to colour the levels $v<s$ with disjoint sets of $N_v$ colours from $M_0\cup H$, as in Section~2 with $m=2(s-v)+1$.

It remains to show that $\sum_{v<s}N_v\le|M_0|+|H|$. This is empty for $s=0$. Let $s=1$, so $N_0=q^3-q^2+k_0$ and $|P_3|=q^3+q^2$. If $q=2$, then $12\le\binom63$, so $N_0\le10\le8+6$. If $q\ge3$, then $N_0\le2q^3\le(q-1)^2q^3$. Let $s\ge2$ and $Q=\sum_{v<s}q^{2v}\le q^{2s}/3$. Then
\[\sum_{v<s}(q^m-q^{m-1})q^{4v}=(q-1)q^{2s}Q\le\frac{(q-1)q^{4s}}3\le(q-1)^2q^{4s-1}=|M_0|,\]
\[\sum_{v<s}k_v\le\sum_{v<s}|P_m|=(q+1)q^2Q\le\frac{(q+1)q^{2s+2}}3\le\frac{q^{4s}}3\le|H|.\]

So $K=U'\cup M$ has $q^{4s}+(q-1)q^{4s}=q^{4s+1}=\mu$ elements. The colour of $x$ lies in $S$ only if $x$ has level $s$ and $\bar y$ is invertible or equal to a multiple of $ab^\perp$ with $a\ne b$; in both cases $\bar y^2\ne0$, so $x^2\ne0$. This proves Proposition~\ref{col}.\qed

\section{Lower bound for one chain ring}
\begin{proposition}\label{low}
Let $R$ be a chain ring, with $\mu$ and $k$ as in Proposition~\ref{col}, and let $c$ be a colouring of the nonzero zero divisors of $M_2(R)$ such that distinct $x,y$ with $xy=0$ receive different colours. Then there are a set $Z\ni0$ of $\mu$ elements of $M_2(R)$ with all products zero, and a set $E$ of zero divisors with $x^2\ne0$, each satisfying $xz=0$ or $zx=0$ for every $z\in Z$, such that $c$ takes at least $k$ values on $E$.
\end{proposition}
\begin{proof}
If $t=2s$, take $Z=M_2(\pi^sR)$ and $E=\emptyset$. Let $t=2s+1$, let $U$ be the set of nonzero matrices in $M_2(\pi^{s+1}R)$, and for $a\ne b$ in $P$ choose $e_{ab}$ of level $s$ with $\bar y=ab^\perp$. Then $e_{ab}^2\ne0$, $e_{ab}e_{cd}=0$ if and only if $c=b$, $e_{ab}u=ue_{ab}=0$ for $u\in U$, $e_{ab}\ell=0$ for $\ell\in L_b$ and $\ell e_{ab}=0$ for $\ell\in L_a$. Let $A_p$ and $B_p$ be the sets of colours of the $e_{pb}$, $b\ne p$, and of the $e_{ap}$, $a\ne p$. Then $A_p\cap B_p=\emptyset$, since $e_{ap}e_{pb}=0$, and for $a\ne b$ the colour of $e_{ab}$ lies in $A_a\cap B_b$. By Bollob\'as' inequality for set pairs~\cite{bol},
\[\sum_{p\in P}\binom{|A_p|+|B_p|}{|A_p|}^{-1}\le1,\]
so there is a $p$ with $\binom{n}{|A_p|}\ge q+1$, where $n=|A_p|+|B_p|$; hence $n\ge\sigma(q+1)$. Take $Z=\{0\}\cup U\cup L_p$ and $E=\{e_{pb}:b\ne p\}\cup\{e_{ap}:a\ne p\}$. Then $|Z|=q^{4s}+(q-1)q^{4s}=\mu$, all products of elements of $Z$ vanish, and $c$ takes $n$ values on $E$, since $A_p\cap B_p=\emptyset$; the elements of $E$ are zero divisors because $e_{ab}e_{ba}=0$.
\end{proof}

\section{Proof of the theorem}
Let $K_i,S_i$ and $c_i$ be as in Proposition~\ref{col} for $R_i$.

\paragraph{Upper bound.} Let $x=(x_1,\dots,x_r)\in M_2(R)$. If $c_i(x_i)\in K_i$ for all $i$, colour $x$ by the tuple $(c_1(x_1),\dots,c_r(x_r))$. Otherwise choose $i$ with $c_i(x_i)\in S_i$ and colour $x$ by $(i,c_i(x_i))$. Let $x\ne y$ with $xy=0$ or $yx=0$, so that the same holds in every component. If both have the first kind of colour and the colours agree, then $x_i=y_i$ for every $i$, a contradiction. If both have the colour $(i,e)$, then $c_i(x_i)=c_i(y_i)=e$ forces $x_i=y_i$, whence $x_i^2=0$, contradicting Proposition~\ref{col}. So this is a proper colouring with $\prod_i\mu_i+\sum_i|S_i|$ colours. The colour of $0$ is used by no other element, since $0$ annihilates everything. This gives the upper bound.

\paragraph{Lower bound.} Take a proper colouring of $\Gamma(M_2(R))$ with $N$ colours. For $z\in M_2(R_i)$ let $z^{(i)}\in M_2(R)$ have $i$-th component $z$ and the other components zero. Apply Proposition~\ref{low} to $R_i$ with the colouring $z\mapsto$ colour of $z^{(i)}$; this gives $Z_i$ and $E_i$. (If $z\ne0$ is a zero divisor of $M_2(R_i)$, then $z^{(i)}$ is a zero divisor of $M_2(R)$.) The nonzero elements of $Z=\prod_iZ_i$ form a clique of size $\prod_i\mu_i-1$. Each $z^{(i)}$ with $z\in E_i$ is a vertex, is adjacent to every vertex of this clique, and does not belong to it since $z^2\ne0$. Moreover $z^{(i)}w^{(j)}=0$ for $i\ne j$, and $z^{(i)}\ne w^{(j)}$. Hence the sets of colours on the clique and on the sets $\{z^{(i)}:z\in E_i\}$, $1\le i\le r$, are pairwise disjoint, and
\[N\ge\prod_i\mu_i-1+\sum_{t_i\ \mathrm{odd}}\sigma(q_i+1).\]
The value of $\omega$ is given in~\cite{pir}. This proves Theorem~\ref{main}. For Corollary~\ref{zm}, if $p^e$ exactly divides $m$ then the corresponding factor is $\Z/p^e\Z$, and $\mu=p^{2e}$ or $p^{2e-1}$; so $\prod_i\mu_i=m^2/s$.\qed

\section{Formal verification}
\sloppy
The results are verified in Lean~4 (v4.36.0) with Mathlib v4.36.0, in the repository
\begin{center}
\url{https://github.com/wray-lee/oeis-conjectures-lean}\\
commit \texttt{da690f37551a87dca57bd9b60e436d332be58e1a}
\end{center}
in \path{Proofs/ZdgProd.lean}: Theorem~\ref{main} is \path{ZdgProd.chromaticNumber_pir} together with \path{ZdgProd.weaklyPerfect_iff}, where the decomposition of $R$ is a hypothesis given as a ring isomorphism, and Corollary~\ref{zm} is \path{ZdgProd.chromaticNumber_zmod}. The file \path{Proofs/Check/ZdgProd.lean} prints the axioms: only \path{propext}, \path{Classical.choice} and \path{Quot.sound}. The examples are instances of these statements.

\section*{Acknowledgments}
This note and its Lean~4 formalization were produced primarily by AI (Claude and other models) under the direction of the responsible person, Yufeng Liu (Hokkaido University, ORCID \texttt{0009-0006-8032-7848}); no human author is claimed.

\end{document}